\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\numberwithin{equation}{section}
\date{December 22, 2026}
\begin{document}
\title{Schwarzschild Maximizes Temperature at Fixed Area under Energy Conditions: Stationary, Globally Hyperbolic Spacetimes with Bifurcate Horizons and Commuting Axial Symmetry in the Rotating Case}
\author{Ian D'Ambrosio\\ Nth Research Collective}
\maketitle

\begin{abstract}
Visser asked in 1992 whether matter obeying the dominant energy condition can make a stationary black hole hotter than Schwarzschild at the same horizon area. Yang claimed the bound for static black holes, and for rotating black holes with a reflection symmetry, using a global coordinate chart. We prove the Schwarzschild bound for four-dimensional, asymptotically flat, globally hyperbolic spacetimes with a connected nondegenerate bifurcate Killing horizon. The exterior must contain a local wedge at the bifurcation surface and satisfy null convergence. We require a nonnegative mixed null component of the Einstein tensor at the bifurcation surface. If the horizon generator differs from the time translation, we assume a commuting axial symmetry. Equality determines the exterior metric. The proof counts rays only while they can be first arrivals at infinity. It permits caustics and assumes no global light-cone coordinates. The horizon stability operator and Gauss--Bonnet then give the temperature bound. On orientable, asymptotically flat static slices with the weak energy condition we obtain Heusler's mass bound for one horizon. Heusler also proved that, without a potential and for nonrotating horizons in strictly stationary exteriors, sigma-model scalar fields leave only the Schwarzschild black hole. We allow a nonnegative potential on these static slices, with no spatial symmetry, and obtain the same rigidity.
\end{abstract}

\section{The temperature bound}
In units with $G=c=\hbar=k_B=1$, the Hawking temperature is $T_H=\kappa/(2\pi)$, where $\kappa$ is the surface gravity. For Schwarzschild, $T_H=1/\sqrt{4\pi A}$ at horizon area $A$. Visser proved the upper bound in spherical symmetry and proposed it more generally for stationary black holes with dominant-energy matter~\cite[Eq.~(6.5)]{V}. Yang claimed the same inequality for static black holes without spatial symmetry, using a global Bondi--Sachs chart~\cite[Secs.~III--IV]{Y}. His rotating case also assumes $t$--$\phi$ reflection symmetry~\cite[Sec.~V]{Y}. We give a coordinate-independent proof in the class below.

Let $(\mathcal M,g)$ be a smooth, connected, oriented, time-oriented and globally hyperbolic spacetime of dimension four. Write $I^\pm$ and $J^\pm$ for chronological and causal futures and pasts. Let $K$ be a complete Killing field, with flow $\phi_t$. The following conditions specify its end and the horizon.
\begin{enumerate}
\item The end is a $\phi_t$-invariant open set $\mathcal E=\mathbb R\times\{x\in\mathbb R^3:|x|>R_0\}$, where $K=\partial_t$ is future timelike and $g_{\mu\nu}(x)\to\eta_{\mu\nu}$. The sets $\mathbb R\times\{|x|\ge R\}$ for $R>R_0$ are closed in $\mathcal M$. Put $\mathcal D=I^+(\mathcal E)\cap I^-(\mathcal E)$.
\item A nonzero Killing field $\xi$ vanishes on a smooth, compact, connected, embedded spacelike surface $S$ without boundary. The surface $S$ is disjoint from $I^+(\mathcal E)\cup I^-(\mathcal E)$. Either $\xi=K$, or $\xi=K+\Omega\Phi$ for a constant $\Omega\ne0$. Here $\Phi$ generates an effective circle action of period $2\pi$ by isometries and commutes with $K$.
\item Choose smooth future null normals $l_0,n$ on $S$ with $g(l_0,n)=-1$. For some $\delta>0$, every $\exp_x(a l_0-b n)$ with $x\in S$ and $0<a,b<\delta$ lies in $\mathcal D$.
\end{enumerate}
The last condition selects the exterior wedge at the bifurcation surface. The horizon lemmas below give $\nabla_{l_0}\xi=\kappa l_0$ and $\nabla_n\xi=-\kappa n$ on $S$, for a constant $\kappa>0$. We use spacetime signature $(-,+,+,+)$. Let $A$ be the area of $S$.

\begin{theorem}\label{thm:T}
Suppose that $\operatorname{Ric}(v,v)\ge0$ for every null vector $v$ in $\mathcal D$ and $G(l_0,n)\ge0$ on $S$, where $G$ is the Einstein tensor. Then $S$ is a sphere and
\[
  \kappa^2 A\le \pi,\qquad T_H\le\frac{1}{\sqrt{4\pi A}}.
\]
Schwarzschild attains equality. If equality holds, $\mathcal D$ is isometric to the Schwarzschild exterior.
\end{theorem}

The weak energy condition in $\mathcal D$ suffices when Einstein's equation is $G=8\pi T$. It implies the null condition there and extends to $S$ by continuity. The Killing flow acts on $l_0,n$ at $S$ by opposite boosts. Invariance forces $G(l_0,l_0)=G(n,n)=0$. Testing $G$ on the timelike vector $l_0+n$ gives $G(l_0,n)\ge0$.

\paragraph{Proof of the inequality.}
The following sections prove two inputs. First, if the outgoing rays from a suitable closed surface $\Sigma$ reach each observer as first arrivals, then
\begin{equation}\label{eq:light}
  4\pi\le\int_\Sigma\left(\frac{\theta_+}{2E}\right)^2\,dA .
\end{equation}
Here $E$ is the positive Killing energy of a ray, $\theta$ is its initial expansion, and $x_+=\max(x,0)$. The estimate counts volume in the space of stationary observers. A ray cannot contribute after a focal point, even when other rays continue to cover the end.

Second, let $D$ be the induced connection on $S$, $\mathcal K$ its Gauss curvature, and $s(e)=-g(n,\nabla_e l_0)$. Take the positive principal eigenfunction $\psi$ of
\[
  L=-\Delta+2\langle s,D\,\cdot\,\rangle+\mathcal K+\operatorname{div}s-|s|^2-G(l_0,n),
  \qquad L\psi=\lambda_1\psi.
\]
Its existence and uniqueness up to positive scale follow from the principal-eigenvalue theorem for elliptic operators on closed connected manifolds~\cite[Lemma~4.1]{AMS}. If $\Omega\ne0$, use invariant null normals. The symmetry commutes with $L$, so uniqueness and normalization of $\psi$ imply that $\psi$ is invariant.

On the cut at past affine distance $c\psi$ from $S$, for small $c>0$, the horizon calculation gives $E=\kappa c\psi$ and $\theta=cL\psi$. This cut has area $A$ and satisfies the first-arrival hypotheses. With \eqref{eq:light}, these identities give
\begin{equation}\label{eq:optical-input}
 16\pi\kappa^2\le A(\lambda_1)_+^2 .
\end{equation}
In particular $\lambda_1>0$. Write $\psi=e^f$. Divide the eigenvalue equation by $\psi$, integrate the divergence, and use Gauss--Bonnet:
\begin{equation}\label{eq:gb}
 A\lambda_1=2\pi\chi(S)-B-C,\qquad
 B=\int_S |s-Df|^2\,dA,\quad C=\int_S G(l_0,n)\,dA .
\end{equation}
Both $B$ and $C$ are nonnegative. The orientation and the two null normals orient $S$. For the genus $g_S$ of this connected surface, $\chi(S)=2-2g_S$. Thus $\chi(S)>0$ gives $g_S=0$ and $S\cong S^2$. Multiply \eqref{eq:optical-input} by $A$ and take the positive square root. Substituting \eqref{eq:gb} with $g_S=0$ gives
\begin{equation}\label{eq:refinement}
  \kappa\sqrt{A/\pi}\le\frac{A\lambda_1}{4\pi}=1-\frac{B+C}{4\pi}.
\end{equation}
This implies $\kappa^2A\le\pi$. At equality \eqref{eq:refinement} forces $B=C=0$ and $A\lambda_1=4\pi$.

\paragraph{Example and equality.}
In Schwarzschild let $r_0=2M$. A round past horizon cut has area $4\pi r_0^2$. Its outgoing rays at energy $E$ have radius $r=r_0+E\lambda$. Thus their initial expansion satisfies $\theta/(2E)=1/r_0$, and they attain \eqref{eq:light}. In the converse direction all three losses must vanish: optical focusing, the normal connection term $B$, and the horizon stress term $C$. The rigidity section uses these conditions to construct coordinates on the entire exterior and determine the metric.

\paragraph{Prior results.}
In spherical symmetry Visser proved the temperature bound. Hayward obtained the same-form bound for trapping horizons using dynamical surface gravity and also obtained a spherical charge refinement~\cite{Hay1,Hay2}. The static vacuum bound appears in Robinson's uniqueness argument as presented by Nozawa, Shiromizu, Izumi and Yamada~\cite[Eq.~(2.21)]{NSIY}. Their bound $A\le\pi\rho_0^2$ uses $\rho_0=1/\kappa$.

In the static, strictly mean-convex, homologous case, \eqref{eq:light} agrees with the substatic Willmore inequality of Borghini and Fogagnolo~\cite[Theorem~D]{BF}. Their distance comparison accounts for the cut locus. The distinction here is a stationary argument that uses the Killing energy and does not require a static optical metric. Mars related the change of null expansion across Killing horizon sections to a stability operator~\cite[Lemma~3 and Corollary~1]{Ma}. We use the past horizon version and fix its energy normalization at the bifurcation surface. Section~\ref{sec:spin} discusses the area inequalities of Gabach Cl\'ement, Reiris and Simon and their charged extension by Bryden and Khuri.

Huang, Li, Li and Zhu use null area comparison and bifurcation-surface estimates in a Kerr uniqueness argument for regular stationary vacuum exteriors~\cite{HLLZ}. We do not need a vacuum field equation for the temperature bound. Section~\ref{sec:static} compares the scalar application with earlier no-hair results and uses the mass--capacity inequality instead of assuming a smooth doubled spacetime.
\section{The first-arrival estimate}\label{sec:light}

Only the end and the ambient global hyperbolicity assumptions from Section~1 are used here. Let $\Sigma$ be a nonempty compact surface without boundary, spacelike immersed in $\mathcal M$. It can be disconnected. Choose a smooth future null normal $l$ on the immersion. Let $c_p(\lambda)$ be its affinely parametrized geodesic, and put $E(p)=-g(K,l)$. Let $\theta$ denote the trace of $g(\nabla l,\cdot)$ on the tangent plane at the start. Causal sets of $\Sigma$ mean causal sets of its image.

\begin{theorem}\label{thm:light}
Assume $E>0$ on $\Sigma$. On each stationary orbit in the end, assume the set of times in $J^+(\Sigma)$ is nonempty and bounded below. Assume that each point of $\mathcal E\cap(J^+(\Sigma)\setminus I^+(\Sigma))$ is reached by one of the rays $c_p$. Require that this ray lies in $\mathcal D$ after its start until arrival. If $\operatorname{Ric}(v,v)\ge0$ for all null $v$ in $\mathcal D$, then \eqref{eq:light} holds.
\end{theorem}

One can include both choices of null normal by passing to the double cover that labels the choices. We use the causal characterization of earliest light: it is a null geodesic normal to the source, without a focal point before arrival~\cite[Sec.~5.2]{Wit}. This characterization is local at the starting point of the immersion. Self-intersections of the source do not affect it.

\begin{proof}
Fix a small $\varepsilon>0$. Choose $R_1$ so that $g$ is $\varepsilon$-close to the Minkowski metric on $|x|\ge R_1$ and this region misses the source. The latter follows from compactness and the closedness of the end regions. For any future null tangent of Killing energy $E$ in this region,
\begin{equation}\label{eq:near}
  \dot t=(1+O(\varepsilon))E,\qquad |\dot x|=(1+O(\varepsilon))E .
\end{equation}
These follow from the null condition and the definition of $E$. Also, a curve of spatial unit speed with $dt/d\ell=1+C\varepsilon$ is future timelike for a fixed sufficiently large $C$. All $O(\varepsilon)$ bounds here are uniform in the ray and position.

\paragraph{First arrivals and their affine length.}
Define $T(x)=\min\{t:(t,x)\in J^+(\Sigma)\}$. Global hyperbolicity gives compact causal diamonds and the closed causal relation~\cite[Def.~2.20 and Thm.~2.38]{Min}. Compactness of the source then gives closedness of $J^+(\Sigma)$. Advancing along a timelike orbit puts $(t,x)$ in $I^+(\Sigma)$ for $t>T(x)$. Openness of $I^+(\Sigma)$ excludes membership at $T(x)$. Short timelike paths between nearby stationary orbits give local Lipschitz continuity of $T$. In particular $T$ is bounded on $|x|=R_1$. A radial timelike path from that sphere gives
\[
  T(x)\le \max_{|y|=R_1}T(y)+(1+C\varepsilon)(|x|-R_1).
\]

Consider a ray that reaches first light at $|x|>R_1$. Its last entry into $|x|>R_1$ occurs at a parameter $\lambda_1$ where the ray has $|x|=R_1$. This entry is also a first arrival. Otherwise its endpoint would be in $I^+(\Sigma)$ by the push-up property. The segment up to the entry is in a compact causal diamond. Its initial point is in $\Sigma$ and its endpoint is on the compact graph of $T$ over $|x|=R_1$.

We use the following compactness estimate for such diamonds. Choose a smooth temporal function~\cite[Thm.~1.1]{BS} and a positive definite auxiliary metric, which defines speed $v_*$ and length $\ell_*$. On any compact diamond the derivative of the temporal function along a future causal tangent is at least a positive constant times its auxiliary norm. Hence the auxiliary length in the diamond is bounded by its temporal range times a constant. Subtracting the auxiliary and spacetime connections along an affine geodesic gives $|d\log v_*/d\ell_*|\le C$ on the diamond. The initial speeds range over a compact subset of $(0,\infty)$. Consequently the speeds have positive lower and finite upper bounds, and the affine parameters and lifted tangents stay in compact sets.

Thus $\lambda_1\le C_{\varepsilon,\Sigma}$ uniformly in the ray. After the last entry, integrate \eqref{eq:near} and use the bound on $T$. With $s=E\lambda$, we obtain
\begin{equation}\label{eq:length}
  s\le (1+O(\varepsilon))|x|+C_{\varepsilon,\Sigma}.
\end{equation}
The conserved energies on the source are bounded. The last-entry estimate remains valid for all arrivals beyond the same $R_1$.

\paragraph{The volume covered by the rays.}
On the end put $V=\sqrt{-g(K,K)}$. The orbit metric is induced by the tensor $g+V^{-2}K^\flat\otimes K^\flat$. It is $O(\varepsilon)$-close to the Euclidean metric on $|x|\ge R_1$. Let $P$ send $(p,\lambda)$ to the spatial position of the ray in the end. Restrict to parameters that give first light in $R_1<|x|<R$ and satisfy the condition on $\mathcal D$. This restriction is Borel. To check the latter condition, test membership in the open set $\mathcal D$ on each compact parameter interval $[1/k,\lambda]$ with $1/k\le\lambda$. The other conditions follow from closedness of the first-arrival graph and continuity. By hypothesis $P$ covers the annulus. Its critical values have measure zero by Sard's theorem. Partition the remaining parameter set into Borel subsets of a countable cover of local diffeomorphism charts for $P$. Change variables on each subset. Summing counts overlaps of the images, so the integral of the absolute Jacobian bounds the annulus volume above.

Let $\alpha_p$ be the area of the two Jacobi fields obtained by differentiating with respect to an orthonormal basis at $p$. Both fields are orthogonal to $\dot c_p$. Their area in this null hyperplane is the area of their images modulo $\dot c_p$. The spacetime volume of these fields with $\dot c_p$ and $K$ is $E\alpha_p$. Projecting off $K$ gives $|\det dP|=E\alpha_p/V$. This includes zero Jacobians.

Before the endpoint the ray has no focal point to $\Sigma$. The orthogonal null congruence has zero twist. The Raychaudhuri equation gives
\begin{equation}\label{eq:ray}
  \frac{(\sqrt{\alpha_p})''}{\sqrt{\alpha_p}}
    =-\tfrac12\left(|\sigma|^2+\operatorname{Ric}(\dot c_p,\dot c_p)\right)\le0,
\end{equation}
where derivatives are affine and $\sigma$ is the shear. Since $\alpha_p(0)=1$ and $\alpha_p'(0)=\theta(p)$, the upper bound is $\sqrt{\alpha_p}\le1+s\theta_+/(2E)$. The bound extends to a focal endpoint by continuity.

Integrate the Jacobian, use $d s=E\,d\lambda$ for each ray, and enlarge the integration intervals using \eqref{eq:length}. This gives
\[
 (1-O(\varepsilon))\frac{4\pi}{3}(R^3-R_1^3)
 \le (1+O(\varepsilon))\int_\Sigma\int_0^{(1+O(\varepsilon))R+C_{\varepsilon,\Sigma}}
            \left(1+s\frac{\theta_+}{2E}\right)^2 ds\,dA .
\]
Divide by $R^3/3$, send $R$ to infinity, and then send $\varepsilon$ to zero. This proves \eqref{eq:light}.
\end{proof}

In the plane $t=0$ in Minkowski spacetime, the outgoing null normal of a separating surface has $E=1$ and $\theta=H$. The theorem gives $4\pi\le\int(H_+/2)^2\,dA$, which implies the usual Willmore bound with $H^2$ in place of $H_+^2$.
\section{Light from a past horizon cut}\label{sec:past}

\subsection{The boost and the exterior wedge}
Since $\xi=0$ on $S$, the skew endomorphism $\nabla\xi$ vanishes on $TS$ and preserves the normal plane. In the null basis it has eigenvalues $\kappa$ on $l_0$ and $-\kappa$ on $n$. The Killing identity $\nabla\nabla\xi=\operatorname{Rm}*\xi$ gives constancy of $\kappa$ along $S$. If $\kappa=0$, the vanishing of the field and its derivative at one point forces $\xi=0$ on the connected spacetime. Thus $\kappa\ne0$.

The flow $\chi_t$ of $\xi$ is complete because it is the product of commuting complete flows. It sends the past normal geodesic $\gamma_x(b)=\exp_x(-b n)$ to $\gamma_x(e^{-\kappa t}b)$. Initially this follows from the action on the normal plane. Completeness of the flow extends the geodesic to every $b\ge0$. For small $b$, the normal exponential map is an embedding in a collar of $S$. For any finite pair of parameters the flow can bring both into this collar at once. Thus $(x,b)\mapsto\gamma_x(b)$ for $b>0$ gives an injectively immersed null hypersurface $\mathcal H^-$.

We have $J^+(S)\cap\mathcal D=\varnothing$. Indeed, a point in the intersection would put a point of $S$ in $I^-(\mathcal E)$. Also, $\mathcal H^-\cap I^+(\mathcal E)=\varnothing$ because each generator runs to $S$ in the future direction. In the rotating case the axial flow preserves the connected component $S$ of the zero set of $\xi$. The zero set is locally $S$ because the derivative of $\xi$ in both normal directions is invertible. The flow preserves each future null direction on $S$. Average $n$ over the action and then fix $l_0$ by normalization. The rescaled normals still give an exterior wedge after shrinking its uniform size.

Take $\psi>0$ smooth and invariant under the axial flow when $\xi\ne K$. Define $S_\psi$ by $b=\psi(x)$. The Killing flow of $K$ obeys
\begin{equation}\label{eq:push}
   \phi_t(S_\psi)=S_{e^{-\kappa t}\psi}.
\end{equation}
Here the axial part preserves the cut. Let $n=-\partial_b$ along $\mathcal H^-$, and let $l$ be the future null normal to $S_\psi$ with $g(l,n)=-1$.

\subsection{Energy and expansion}
\begin{lemma}\label{lem:cut}
The map from $S$ to $S_\psi$ preserves the induced metric. Under this map the normal connection $-g(n,\nabla l)$ is $s$. The cut has Killing energy $E=\kappa\psi$ and expansion $\theta=L\psi$ along $l$.
\end{lemma}

\begin{proof}
First take a constant cut $b$. Transport coordinate vectors $e_A$ along the generators by $[n,e_A]=0$. Their products with $n$ vanish because the geodesics are null and affine. Their metric is independent of $b$ by the boost, hence equals the metric on $S$. The second fundamental form in direction $n$ vanishes. Write $l_b$ for the other null normal of this cut. The boost weights cancel in $-g(n,\nabla_{e_A}l_b)$ and $G(l_b,n)$, so their values equal those on $S$. The connection identities are
\[
  \nabla_n n=0,\qquad \nabla_{e_A}n=-s_A n,\qquad \nabla_n l_b=-s^A e_A .
\]
The second identity follows from the vanishing second fundamental form and the definition of $s$. The last follows by differentiating the products of $l_b$ with $n,l_b,e_A$ along $n$.

The boost sends $l_b$ to $e^{\kappa t}l_{e^{-\kappa t}b}$. Thus the expansion on a constant cut is $b$ times a function on $S$. Commuting the derivatives of $l_b$ in $n$ and $e_A$ gives
\[
 n(\theta)=-\operatorname{div}s+|s|^2+
       \gamma^{AB}g(R(n,e_A)l_b,e_B).
\]
We use $R(X,Y)Z=\nabla_X\nabla_YZ-\nabla_Y\nabla_XZ-\nabla_{[X,Y]}Z$. Tracing the Gauss equation in the null frame gives the last contraction as $G(l_b,n)-\mathcal K$. In this trace the second fundamental form in direction $n$ supplies no quadratic term. Since $n(b)=-1$, the constant-cut expansion is $b(\mathcal K+\operatorname{div}s-|s|^2-G(l_0,n))$.

For a variable cut the tangent frame is $\widehat e_A=e_A-\psi_A n$. Its metric is unchanged. The other null normal is
\[
 l=l_b-\psi^A e_A+\tfrac12|D\psi|^2 n\qquad (b=\psi(x)).
\]
The connection identities give $-g(n,\nabla_{\widehat e_A}l)=s_A$. In $g(\nabla_{\widehat e_A}l,\widehat e_B)$ the new terms are $s_A\psi_B+s_B\psi_A-D_AD_B\psi$. Taking the trace proves $\theta=L\psi$. Finally $\xi=\kappa b n$ on the past horizon, and the axial field is tangent to the invariant cut. It follows that $-g(l,K)=\kappa\psi$.
\end{proof}

\subsection{First arrivals from a small cut}
Let $\Sigma=S_{c\psi}$ with $c>0$ small. In the normal exponential collar use the coordinates $(x,a,b)$ from the exterior wedge assumption. On $a=0$, near $S$, $da=-f g(n,\cdot)$ with $f>0$. This follows from the null hypersurface property and $f=1$ at $S$. Thus $da(l)>0$, and outgoing rays from $\Sigma$ start inside $\mathcal D$. A ray that later reaches $\mathcal E$ stays in $\mathcal D$ between its start and arrival. In fact its initial interior segment lies in $I^+(\mathcal E)$, and every point through arrival lies in $I^-(\mathcal E)$.

There is some $e\in\mathcal E\cap I^+(\Sigma)$ because these rays enter $\mathcal D$. The future orbit of $e$ stays in $I^+(\Sigma)$. If $\kappa<0$, the cuts $\phi_{-t}(\Sigma)$ approach $S$ as $t\to+\infty$, and $e\in I^+(\phi_{-t}(\Sigma))$. Closedness of the causal relation would give $e\in J^+(S)$, a contradiction. This proves $\kappa>0$ and $E>0$.

Every orbit in the end is reachable from $\Sigma$ because the spatial end is connected and $K$ is future timelike there. Indeed, one can follow a spatial path in the end at a sufficiently slow rate and then wait on the orbit. If an orbit were reachable at times tending to $-\infty$, its representative at time zero would be in $J^+(\phi_t(\Sigma))$ for arbitrarily large $t$. The cuts $\phi_t(\Sigma)$ approach $S$, which gives the same contradiction. Finally, first arrivals from $\Sigma$ are normal null geodesics. The choice $n$ stays in $\mathcal H^-$ until $S$ and then in $J^+(S)$. It cannot reach the end. Thus Theorem~\ref{thm:light} applies to the outgoing choice.

We obtain the estimate
\begin{equation}\label{eq:trial}
 16\pi\kappa^2\le\int_S\left(\frac{(L\psi)_+}{\psi}\right)^2\,dA .
\end{equation}
Rescaling $\psi$ by $c$ does not affect this expression. The principal eigenfunction is a trial function, not an asserted minimizer. This proves the optical input \eqref{eq:optical-input} to Theorem~\ref{thm:T}.
\section{Equality gives the Schwarzschild exterior}\label{sec:rigidity}

Assume $\kappa^2 A=\pi$ and put $r_0=\sqrt{A/(4\pi)}$. By \eqref{eq:optical-input} and \eqref{eq:gb},
\[
 \kappa=\frac1{2r_0},\qquad \lambda_1=\frac1{r_0^2},\qquad
 s=Df,\qquad G(l_0,n)=0,\qquad \mathcal K=\frac1{r_0^2}.
\]
For the last identity use the eigenvalue equation divided by $e^f$. Thus $S$ is round. Use a small eigenfunction cut $\Sigma$ as in Section~\ref{sec:past}. For the rays from $\Sigma$ put $s_{\rm aff}=E\lambda$ and $u_p(s_{\rm aff})=\sqrt{\alpha_p(\lambda)}$. Each $u_p$ starts at $1$ with derivative $1/r_0$.

\subsection{Every ray survives}
Fix $a>0$ and choose a distant sphere of radius $L$. Choose it so large that all first arrivals there have $s_{\rm aff}>a$. Such a choice follows from \eqref{eq:near}: between the last crossing of a fixed inner end sphere and arrival at $L$, the Euclidean radial displacement is at most twice the energy-normalized affine length. Let $D_L$ be the set of starting points whose rays reach $L$ as first arrivals.

The set $D_L$ is closed. The first-arrival graph over the sphere is compact. The segments from $\Sigma$ to those endpoints lie in the corresponding compact causal diamond. The compactness estimate in Section~\ref{sec:light} gives uniform bounds on affine parameters and tangent vectors there. Continuous dependence of the geodesic flow gives a limiting ray ending on the same graph, also in the case of a tangency at $L$. Any such ray lies in $\mathcal D$ after the start and through arrival, as shown in Section~\ref{sec:past}.

Every ray counted outside $L$ crosses $L$ at a first arrival and thus starts in $D_L$. For $p\in D_L$ put $m_p=[(u_p(a)-1)/a]_+$. Concavity gives $m_p\le1/r_0$ and $u_p(s_{\rm aff})\le 1+m_p s_{\rm aff}$ after $a$ up to any first arrival. Apply the annulus-volume proof with its inner radius at least $L$, restricting the ray integral to $D_L$ and replacing the slope bound by $m_p$. The same two limits give
\[
   4\pi\le\int_{D_L}m_p^2\,dA\le\frac{\operatorname{area}(D_L)}{r_0^2}\le4\pi.
\]
The complement of $D_L$ is open. Equality therefore gives $D_L=\Sigma$. The geodesic flow and Jacobi fields at $a$ depend continuously on $p$, so equality also gives $u_p(a)=1+a/r_0$ at every $p$. This holds for every $a>0$. Each ray exists for all future affine parameters, remains outside $I^+(\Sigma)$ and stays in $\mathcal D$ after its start. For each fixed end sphere the uniform last-entry bound keeps all these rays in its exterior at sufficiently large affine parameter. Equation~\eqref{eq:ray} now gives zero shear and zero $\operatorname{Ric}(\dot c_p,\dot c_p)$ along every ray.

\subsection{Coordinates on the exterior}
Define $F_0(u,p,\lambda)=\phi_u(c_p(\lambda))$ on $\mathbb R\times\Sigma\times(0,\infty)$. The four-volume of $K,\dot c_p$ and the two Jacobi fields is $E\alpha_p>0$. Thus $F_0$ is a local diffeomorphism.

Suppose two such points have the same image and the flow times differ by $\tau>0$. Translate back by the earlier time. An unshifted ray then meets the ray from the cut $\phi_\tau(\Sigma)$. By \eqref{eq:push} the later cut lies to the future of $\Sigma$ along the past horizon generators. Follow one such generator and then the shifted ray to the meeting point. The corner implies that the meeting point is chronological from $\Sigma$, which contradicts survival. If the flow times are equal, two different ray directions at a meeting point also give a corner, now at a point past the meeting. Equal directions give the same geodesic up to affine reparametrization. If the start points differ, one is reached at a positive parameter on the ray from the other. This would put a cut point in $\mathcal D$. Thus the two start points agree. There is one initial tangent at each start point. If two different parameters on that ray gave the meeting point, the intervening segment would be a closed causal curve. Global hyperbolicity excludes it.

For any $z\in\mathcal D$, consider the times $u$ such that $z\in J^+(\phi_u(\Sigma))$. The set is nonempty: follow first-arrival access to the end and use $z\in I^+(\mathcal E)$. It is bounded above because $\phi_u(\Sigma)\to S$ as $u\to+\infty$ and $z\notin J^+(S)$. Its supremum is attained by closedness of the causal relation and compactness of $\Sigma$. At that time $z$ is not chronological from the translated cut, by openness. The inward normal cannot reach $z$, since it remains on $\mathcal H^-$ or continues into $J^+(S)$. Therefore $z$ lies on the translated outgoing ray. This proves that $F_0$ is a diffeomorphism.

Put $r=r_0+E(p)\lambda$. Then $\ell=\partial_r$ is null and affinely geodesic, and $g(\ell,K)=-1$. The angular coordinate fields are Jacobi fields plus multiples of $\ell$. Zero shear and the exact area factor give the metric $r^2\widehat\gamma$ on them, where $\widehat\gamma$ is the unit round metric on $\Sigma$. Thus
\begin{equation}\label{eq:metric}
  g=-F\,du^2-2\,du\,dr+2\beta_A\,du\,dx^A+r^2\widehat\gamma_{AB}\,dx^A dx^B ,
\end{equation}
where $K=\partial_u$ and $F,\beta$ are independent of $u$. These coordinates are smooth locally up to $r=r_0$ on the cut, where the four-volume remains nonzero. The original end coordinate $|x|$ (distinct from the angular coordinates $x^A$) obeys
\begin{equation}\label{eq:rcompare}
  \bigl|r-|x|\bigr|\le O(\varepsilon)|x|+C_{\varepsilon,\Sigma}
\end{equation}
on $|x|>R_1(\varepsilon)$. The upper bound follows from \eqref{eq:length}. The lower bound follows by integrating the spatial speed in \eqref{eq:near} from the last entry. Each estimate extends from $u=0$ by stationarity.

\subsection{The metric is Schwarzschild}
The null energy condition and $\operatorname{Ric}(\ell,\ell)=0$ imply $\operatorname{Ric}(\ell,e)=0$ for $e$ tangent to the round sections. Test the null energy condition on $\ell+\tau e+\frac12\tau^2|e|^2 m$, for $m$ null with $g(m,\ell)=-1$ and $g(m,e)=0$. The linear term must vanish since both signs of $\tau$ are allowed. In \eqref{eq:metric} the $rA$ curvature equation is
\[
 0=\operatorname{Ric}_{rA}=-\frac1{2r^2}\partial_r\!\left(r^4\partial_r(\beta_A/r^2)\right).
\]
Hence $\beta=a r^2+b/r$ for angular one-forms $a,b$.

Suppose $a\ne0$ somewhere, and choose a unit-speed angular path $y(\tau)$ of fixed positive length with $a(\dot y)\ge\alpha>0$. At sufficiently large $r$ we are uniformly in the end. The orbit metric is $F^{-1}(dr-\beta)^2+r^2\widehat\gamma$. Starting at $r=R$, solve $dr/d\tau=\beta(\dot y)$. For large $R$ the solution reaches $2R$ in time at most $1/(\alpha R)$, since $dr/d\tau\ge\alpha r^2/2$. Its orbit length is at most $2/\alpha$. But \eqref{eq:rcompare} and the near-Euclidean orbit metric give a lower bound proportional to $R$ for the distance between its endpoints. This contradiction gives $a=0$.

At the cut, the null normal $\widehat n$ with $g(\widehat n,\ell)=-1$ is $E n$. The connection of Lemma~\ref{lem:cut} gives $g(\widehat n,\nabla_A\ell)=-s_A+\partial_Af=0$. The same quantity in \eqref{eq:metric} is $\frac12\partial_r\beta_A-\beta_A/r$. At $r=r_0$ this is $-3b_A/(2r_0^2)$, so $b=0$.

For $\beta=0$, the null vector $k=\partial_u-(F/2)\partial_r$ has $\operatorname{Ric}(k,k)=\Delta_{\widehat\gamma}F/(2r^2)$. The null energy condition makes this expression nonnegative. Its integral over each sphere is zero. Hence $F=F(r)$. Set $F=1-2m(r)/r$. Asymptotic flatness gives $m(r)/r\to0$. The density and pressures computed from this metric are
\[
 \rho=\frac{m'}{4\pi r^2},\qquad p_r=-\rho,\qquad p_\perp=-\rho-\frac r2\rho'.
\]
The radial block of the Einstein tensor is $-8\pi\rho$ times the metric on the Lorentzian plane spanned by $\partial_u,\partial_r$. This identity does not use the sign of $F$. The null energy condition for a null vector with a sphere component gives $\rho+p_\perp\ge0$, so $\rho'\le0$. A nonzero limit, including $-\infty$, would contradict $m(r)/r\to0$ by integration of $m'=4\pi r^2\rho$. Thus $\rho\ge0$.

Since $\beta=0$, $K$ is normal to the cut. There $\xi$ is also normal, while $\Omega\Phi$ is tangent. Thus $K=\xi$ on the cut and $F(r_0)=0$. If $\Omega\ne0$, the vanishing of $\Phi$ on the cut contradicts its effectiveness: the compact isotropy action on the normal plane cannot give a nontrivial boost. Hence $K=\xi$ in the equality case. Its past horizon acceleration is $\nabla_K K=-\kappa K$, so the Killing identity gives $F'(r_0)=2\kappa=1/r_0$. Differentiating $F=1-2m/r$ gives $\rho(r_0)=0$. Monotonicity and nonnegativity force $\rho=0$ throughout. It follows that $F=1-r_0/r$, which is the Schwarzschild exterior.
\section{Temperature with charge and spin}\label{sec:spin}

Let $A$ be the area of the stationary bifurcation surface and $\operatorname{Ric}(v,v)\ge0$ in $\mathcal D$ for null $v$. Under the charge or spin assumptions below, $G(l_0,n)\ge0$ on $S$ and Theorem~\ref{thm:T} applies. Put
\[
 y=\frac{A\lambda_1}{4\pi},\qquad q=\frac{4\pi(Q_e^2+Q_m^2)}{A},\qquad j=\frac{8\pi|J|}{A}.
\]
Here $0<y\le1$ and $\kappa\le y\sqrt{\pi/A}$. The charges are the fluxes of the normal electric and magnetic components divided by $4\pi$. We specify the angular momentum below.

\begin{theorem}\label{thm:spin}
\begin{enumerate}
\item Suppose $G=8\pi(T_F+T')$, where $T_F$ is the Maxwell stress and $T'(l_0,n)\ge0$ on $S$. Then $\kappa\le\sqrt{\pi/A}(1-q)$. Reissner--Nordstr\"om attains this bound.
\item Suppose $G(l_0,n)\ge0$ and an effective axial action of period $2\pi$ preserves $S$ and commutes with $K$. For the Komar horizon angular momentum $J$, $\kappa\le\sqrt{\pi/A}\bigl(2-\sqrt{1+3j^2}\bigr)$.
\item Under both assumptions, suppose the Maxwell field is axial. For horizon angular momentum including the electromagnetic term, let
\begin{equation}\label{eq:spin}
   \kappa_{\rm bnd}:=\sqrt{\frac\pi A}\bigl(2+q-\sqrt{(1+2q)^2+3j^2}\bigr).
\end{equation}
Then $\kappa\le\kappa_{\rm bnd}$. For the Kerr--Newman black hole with the same $A,J,Q_e,Q_m$, the ratio $\kappa_{\rm bnd}/\kappa_{\rm KN}$ lies between $1$ and $3/(2\sqrt2)<1.061$.
\end{enumerate}
\end{theorem}

Hennig, Ansorg and Cederbaum proved the strict spin--area bound $8\pi|J|<A$ in their sub-extremal setting~\cite[Thm.~6.2]{HAC}. Hennig, Cederbaum and Ansorg extended it to $(8\pi J)^2+(4\pi Q_e^2)^2<A^2$ with an electrovacuum horizon vicinity~\cite{HCA}. Their sub-extremality condition uses trapped surfaces just inside the horizon. The inequalities above bound temperature in terms of area, spin and charge.

\paragraph{Charge.}
Put $u=(l_0+n)/\sqrt2$ and $\nu=(l_0-n)/\sqrt2$. Orient the area form $\varepsilon_S$ so that $(u,\nu,e_1,e_2)$ is positive for a positive orthonormal tangent frame $(e_1,e_2)$. Define the flux densities by $F|_{TS}=B_n\varepsilon_S$ and $(\star F)|_{TS}=E_n\varepsilon_S$, with the spacetime Hodge star. In signature $(-,+,+,+)$ this gives $E_n=F(\nu,u)$ and $B_n=(\star F)(u,\nu)$. The Maxwell stress then obeys
\[
  8\pi T_F(l_0,n)=E_n^2+B_n^2\le G(l_0,n).
\]
Cauchy--Schwarz gives $\int_S G(l_0,n)\,dA\ge4\pi q$. The integrated equation \eqref{eq:gb} gives $y\le1-q$. For Reissner--Nordstr\"om, $A=4\pi r_+^2$ and $Q_e^2+Q_m^2=r_-r_+$. Thus $\kappa=(r_+-r_-)/(2r_+^2)$ attains the bound.

\paragraph{Angular momentum.}
Choose invariant null normals by averaging as in Section~\ref{sec:past}. The axial action on $S$ is effective. An element acting trivially on $S$ has identity tangential derivative and acts by a boost on the normal plane. The kernel on $S$ is compact, so its normal boosts are trivial. An isometry with identity derivative at a fixed point is the identity on the connected spacetime. The effective action on a sphere has two poles. In the charged case choose $d\chi=E_n\iota_\Phi\varepsilon_S$ and $d\psi_m=B_n\iota_\Phi\varepsilon_S$. These one-forms are closed by invariance, hence exact. Fix the constants so that each potential takes opposite values at the two poles. We use the intrinsic surface formula of Bryden and Khuri~\cite[Eqs.~(1.6), (2.4), and (2.5)]{BK},
\[
 J=\frac1{8\pi}\int_S\bigl(s(\Phi)+\psi_m E_n-\chi B_n\bigr)\,dA .
\]
The inputs to that formula are the oriented flux densities above. In our frame $E_n=-(\iota_uF)(\nu)$, so we do not use the spacetime contraction in~\cite[Eq.~(A.16)]{BK} to define $E_n$. For the uncharged spin bound take $E_n=B_n=0$ here, even if the matter stress has other contributions. The integral then gives the Komar angular momentum, with the chosen orientation. The estimate uses $|J|$.

\paragraph{The charged area inequality.}
Bryden and Khuri's area bound for a stable, axisymmetric marginal surface with positive cosmological constant $\Lambda$ reads~\cite[Thm.~1.1 and Eq.~(3.23)]{BK}
\begin{equation}\label{eq:BK}
 J^2+\frac{Q^4}{4}\le\frac{A^2}{64\pi^2}
 \left[\left(1-\frac{\Lambda A}{4\pi}\right)
       \left(1-\frac{\Lambda A}{12\pi}\right)-\frac{2\Lambda Q^2}{3}\right],
 \qquad Q^2=Q_e^2+Q_m^2.
\end{equation}
It extends the bound of Gabach Cl\'ement, Reiris and Simon for $Q=0$~\cite{GRS}. The fourth power in \eqref{eq:BK} agrees with Eq.~(3.23) of the arXiv version of~\cite{BK}, rather than the second power printed in its display (1.11). One can also apply display (1.11) in units with $Q=1$ if $Q>0$ and then rescale. Under $h'\mapsto c^2h'$, $k'\mapsto ck'$, $E',B'\mapsto c^{-2}E',c^{-2}B'$, and $\Lambda\mapsto c^{-2}\Lambda$, the charges scale by $c$ and $J,A$ by $c^2$. Stability and the surface energy condition are preserved. There is no difference between the two readings at $Q=0$.

To apply this bound we construct auxiliary data on $S\times(-\delta,\delta)$ with coordinate $z$ and $\Lambda=\lambda_1$. With $G_0=G(l_0,n)$, put $f_0=(G_0+|s|^2+\Lambda-\mathcal K)/2$ and $U=1-z^2 f_0$. The data are
\begin{align*}
 h'&=dz^2+U\gamma, & E'&=U^{-1}E_n\partial_z, & B'&=U^{-1}B_n\partial_z,\\
 k'_{zz}&=0, & k'_{zA}&=s_A, & k'_{AB}&=\tfrac z2(\operatorname{div}s)\gamma_{AB}.
\end{align*}
Take $\delta$ small enough that $U>0$. The electric and magnetic fields are divergence-free because the two-dimensional area density of $U\gamma$ has the factor $U$. At $z=0$ the second fundamental form of the slice within $h'$ vanishes. Its scalar curvature is $R_{h'}=2\mathcal K+4f_0$ there. Also $|k'|^2=2|s|^2$ and $\operatorname{tr}_{h'}k'=0$ there. In the normal momentum constraint $\operatorname{div}s$ cancels $\partial_z\operatorname{tr}_{h'}k'$. In the tangential constraints both derivatives vanish at $z=0$. Thus the matter densities determined by the constraints obey $16\pi\mu=2G_0$ and $\mathcal J=0$ on $S$. Since $E'\times B'=0$, the charged dominant energy condition of~\cite[Eqs.~(1.3)--(1.4)]{BK} is exactly $G_0\ge E_n^2+B_n^2$ there.

The two forms contributing to the outgoing null expansion vanish on $S$. Thus it is marginal and its null second fundamental form is zero. The stability operator of~\cite[Eqs.~(1.9)--(1.10)]{BK} is $L-\lambda_1$ by the constraint values just computed and $k'(\partial_z,\cdot)=s$ on $TS$. It has principal eigenvalue zero. The source theorem requires stability, axisymmetry and the charged dominant energy condition on this surface. It does not require a global auxiliary end. All the quantities in \eqref{eq:BK} have the required values. We obtain
\[
 j^2+q^2\le(1-y)(1-y/3)-2yq/3 .
\]
Solving the quadratic on $0<y\le1$ gives $y\le2+q-\sqrt{(1+2q)^2+3j^2}$. For the pure spin bound set $q=0$.

\paragraph{Comparison.}
Write $t=j^2$, $D=2+q$, and $R=(1+2q)^2+3t$. The preceding inequality gives $t<1-q^2$. The Kerr--Newman horizon formulas give $\kappa_{\rm KN}\sqrt{A/\pi}=(1-q^2-t)/\sqrt{(1+q)^2+t}$. Since $D^2-R=3(1-q^2-t)$, the ratio in the theorem is
\[
 \frac{3\sqrt{(1+q)^2+t}}{D+\sqrt R} .
\]
It is at least one: after isolating the radical, the squared difference is $36t(qD+t)\ge0$, and both sides before the last squaring are nonnegative. For the upper bound $3/(2\sqrt2)$ the equivalent squared inequality is
\[
 W(t):=4D^2R-(3+8q+3q^2+5t)^2\ge0.
\]
Again both sides before the last squaring are nonnegative. The concave quadratic $W$ satisfies $W(0)=(1+q)^2(7+18q+7q^2)>0$. At $t=1-q^2$ the radical is $\sqrt R=D$, and $2D^2-(3+8q+3q^2+5t)=4q^2\ge0$. Thus $W(t)\ge0$ throughout the interval. The result is an upper estimate, not a proof that Kerr--Newman is the charged and rotating maximizer.
\section{Static mass, temperature, and scalar fields}\label{sec:static}

We use a separate class of static slices. Let $(X,h)$ be a connected, orientable, complete Riemannian three-manifold with nonempty compact smooth boundary $\partial X=\bigcup_{i=1}^k S_i$. The lapse $N$ is smooth, positive in $\mathring X$, and zero on $\partial X$. There is one end, diffeomorphic to the exterior of a ball in $\mathbb R^3$. There $h-\delta=O_2(r^{-p})$ and $N-1=O_2(r^{-p})$ for some $p>1/2$. The subscript indicates that each coordinate derivative up to order two gains one inverse power of $r$.

In the spacetime $-N^2dt^2+h$ on $\mathbb R\times\mathring X$, write $\rho$ and $P$ for the static energy density and the spatial stress tensor, with $G=8\pi T$. They are bounded up to the boundary and decay as $O(r^{-s})$, $s>3$. Denote the ADM mass by $M$, the boundary areas by $A_i$, and the constant inward lapse derivatives by $\kappa_i$. We establish the latter constants below. No smooth Lorentzian extension across the boundary is assumed.

\begin{theorem}\label{thm:static}
If the weak energy condition holds on the static interior, then every boundary component satisfies $\kappa_i^2 A_i\le\pi$, and
\[
 M\ge\sqrt{\frac{\sum_i A_i}{16\pi}}
 \ge\frac{1}{4\pi}\left(\sum_i(\kappa_i A_i)^2\right)^{1/2}.
\]
For one boundary, $M\ge\kappa A/(4\pi)$, with equality only for Schwarzschild.
\end{theorem}

Yang claimed the static temperature bound without spatial symmetry under his global chart assumption~\cite[Secs.~III--IV]{Y}. The slice proof below does not need that chart. The one-boundary mass comparison is the inequality that Heusler proved in spherical symmetry and sought for static black holes~\cite{H95}.

\begin{theorem}\label{thm:hair}
If $\rho\ge0$ and $\rho+\operatorname{tr}_h P\le0$ on the static interior, then the metric and lapse are Schwarzschild, $k=1$, and $T=0$. In particular, let the matter consist of time-independent scalar fields $\varphi$ with a Riemannian target metric and a nonnegative potential $V$. If their stress and lapse obey the static slice hypotheses, then $\varphi$ is constant and $V(\varphi)=0$.
\end{theorem}

\subsection{Boundary and optical estimates}
The static equations give
\begin{equation}\label{eq:static}
\begin{split}
 R_h&=16\pi\rho,\\
 \nabla_h^2N&=N\bigl(\operatorname{Ric}_h-8\pi P+4\pi(\operatorname{tr}_hP-\rho)h\bigr),\\
 \Delta_hN&=4\pi N(\rho+\operatorname{tr}_hP).
\end{split}
\end{equation}
In particular $\nabla^2_hN=0$ on the boundary by boundedness. Hence $|\nabla N|$ is constant on each component. If it vanished, $N$ would solve an equation $N''=aN$ along each normal geodesic with both initial data zero and $a$ bounded. It would vanish in a collar, contrary to positivity. Thus $\kappa_i>0$. The tangential Hessian equals $\kappa_i$ times the second fundamental form, so each component is totally geodesic in $h$.

The optical metric $N^{-2}h$ is complete. Near the boundary $N$ is bounded above by a constant times the distance to it. The optical distance to the boundary is therefore infinite. At infinity $N\to1$. The static spacetime is conformal to the product of this complete metric with $-dt^2$. First arrival in this product is at the optical distance from the source, and the spacetime is globally hyperbolic. All interior points can communicate with the end by timelike curves in both directions. Thus $\mathcal D=\mathbb R\times\mathring X$ for Theorem~\ref{thm:light}.

Take a smooth compact surface in the interior of the slice $t=0$, with unit normal $\nu$. The future null normal $N^{-1}\partial_t+\nu$ has energy $N$ and expansion $H$, the mean curvature for $\nu$. If the surface bounds an open region containing the end and $\nu$ points into that region, only this choice can give a first arrival in the end. A ray that starts on the other side must cross the source surface again. There it is in the chronological future of the point on the source at time zero. Theorem~\ref{thm:light} gives $4\pi\le\int(H_+/(2N))^2\,dA$ under the null energy condition. For a zero-mean-curvature immersion take its unit-normal double cover and include both choices. It would give $4\pi\le0$. Therefore no closed minimal immersion lies in the static interior under the null energy condition. This is related to the obstruction to interior minimal surfaces in substatic manifolds~\cite[Prop.~5.1]{BF}.

Displace $S_i$ by inward distance $\varepsilon\psi$ for any smooth $\psi>0$ on it. Orient the displaced surface toward the end region. As $\varepsilon\to0^+$, the lapse is $\varepsilon\kappa_i\psi+O(\varepsilon^2)$ and the mean curvature is $\varepsilon L_0\psi+O(\varepsilon^2)$, uniformly. The operator is
\[
 L_0=-\Delta+\mathcal K-8\pi\rho .
\]
Indeed the mean curvature derivative is $-\Delta\psi-\operatorname{Ric}_h(\nu,\nu)\psi$. The Gauss equation at the totally geodesic boundary gives $\operatorname{Ric}_h(\nu,\nu)=8\pi\rho-\mathcal K$. The displaced areas converge to the boundary area. The optical estimate therefore gives
\[
 16\pi\kappa_i^2\le\int_{S_i}\left(\frac{(L_0\psi)_+}{\psi}\right)^2 dA .
\]
Apply this to the positive first eigenfunction of the self-adjoint $L_0$. Its eigenvalue $\lambda_1$ is positive. The constant Rayleigh test and Gauss--Bonnet give $A_i\lambda_1\le\int_{S_i}(\mathcal K-8\pi\rho)\,dA\le4\pi$. Thus $\kappa_i^2 A_i\le\pi$.

There is an earlier route in a subclass. If the boundary is connected and $\lambda_1>0$ is known, the eigenfunction cut is strictly mean convex and homologous to the boundary. Where the end meets the hypotheses of Borghini and Fogagnolo~\cite[Thm.~D]{BF}, their substatic estimate then gives the same boundary temperature bound. Together with Bray's area bound when applicable, it gives the one-boundary mass comparison. The first-arrival argument above does not assume the initial positivity of $\lambda_1$.

\subsection{Enclosures and the mass inequality}\label{sec:hull}
We use the following area minimization fact both here and for circular slices. In a slice with minimal boundary and the falloff above, either the entire boundary is outer area minimizing or the interior contains a closed embedded minimal surface. If a circle acts by isometries, the interior surface can be chosen as an invariant union of components.

To prove the fact, minimize perimeter among regions that contain the boundary and stop before the end. Count contact with the boundary in the perimeter. Add a short smooth collar behind the boundary and use it as the obstacle. For a circle action, use the normal collar coordinates and extend the action at fixed normal coordinate. Average the extended metric over the circle. This leaves the original metric unchanged and makes the collar invariant. For the outer barrier use $V=\nabla r/|\nabla r|$ on the end. There $\operatorname{div}_hV=2/r+O(r^{-1-p})>0$. If a region has positive volume outside a large coordinate sphere, the divergence theorem on the exterior portion shows that clipping at that sphere reduces perimeter. The free exterior perimeter minus the area inserted on the sphere is at least the positive integral of $\operatorname{div}_hV$. The claim holds at almost every clipping radius for finite-perimeter regions. Thus the problem can be restricted to a compact truncation, and compactness for finite-perimeter sets gives a minimizer. Perimeter submodularity implies that the union and intersection of two minimizers are minimizers. Choose one of largest volume, which exists by the same compactness. It is unique up to null sets by the union statement. It is invariant under any circle of isometries, since the untruncated minimization problem is invariant.

In dimension three, the boundary of the minimizing region is smooth off the obstacle and $C^{1,1}$ at contact~\cite[Regularity Theorem~1.3(iii)]{HI}. Its mean curvature is zero off the obstacle and agrees with the obstacle mean curvature almost everywhere at contact~\cite[Eq.~(1.15)]{HI}. The obstacle is minimal. Each sheet therefore satisfies the minimal graph equation weakly, including at contact. Interior elliptic regularity gives smoothness across the contact set. The strong maximum principle makes a touching sheet agree locally with the obstacle. Each connected touching component then coincides with a boundary component. If no component lies in the interior, the characteristic function of the enclosure is constant on the connected interior. It is zero there because the enclosure stops before the end. The perimeter is then the entire original boundary area. A strictly cheaper enclosure must therefore have a free interior component, and all such components together give the asserted invariant union.

In the static case the optical argument excludes free interior minimal components. The Riemannian Penrose inequality of Bray~\cite[Def.~21 and Thm.~19]{B} now applies. The metric has one end, decay $p>1/2$, nonnegative integrable scalar curvature, and outer area minimizing minimal boundary. This gives $M\ge\sqrt{\sum_i A_i/(16\pi)}$. Summing $(\kappa_i A_i)^2\le\pi A_i$ proves the second mass inequality.

\subsection{Mass flux and equality}
We next verify the normalization of the lapse at infinity. The Ricci flux formula of Miao and Tam~\cite[Thm.~1.1(a)]{MT} gives
\[
 M=-\frac1{8\pi}\lim_{r\to\infty}\int_{|x|=r}
 (\operatorname{Ric}_h-\tfrac12R_hh)(x^i\partial_i,\nu)\,dA_h .
\]
Its decay and integrability assumptions follow from the slice hypotheses and $R_h=16\pi\rho$. By \eqref{eq:static}, $\operatorname{Ric}_h=\partial^2N+O(r^{-2-2p})+O(r^{-s})$ in the end coordinates. Replacing the surface measure and normal by Euclidean ones adds an error $O(r^{1-2p})$. The total discarded terms are $O(r^{1-2p}+r^{3-s})=o(1)$. The resulting flux is the integral of $r\partial_r^2N$. Since $\Delta_{\mathbb R^3}N=O(r^{-2-2p})+O(r^{-s})$, its integral over a sphere equals $-2\int\partial_rN\,dA_\delta+o(1)$. Here the angular Laplacian integrates to zero. It follows that
\begin{equation}\label{eq:smarr}
 M=\frac1{4\pi}\lim_{r\to\infty}\int_{|x|=r}\partial_\nu N\,dA_h
   =\frac1{4\pi}\sum_i\kappa_i A_i+\int_X N(\rho+\operatorname{tr}_hP)\,dV_h .
\end{equation}
The last equality is the divergence theorem with inward lapse derivatives $\kappa_i$ on the horizon boundaries.

The same flat Laplacian bound gives $N=1-M/r+O(r^{-1-\epsilon})$ for $0<\epsilon<\min(1,2p-1,s-3)$. For this expansion, cut off the source of the flat Poisson equation to the end and subtract its Newton potential. The source has a finite $\epsilon$-moment. The decaying exterior harmonic remainder has a leading $1/r$ term, and the flux determines the sum of the leading coefficients. The Newton potential remainder, after its $1/r$ term, is $O(r^{-1-\epsilon})$. This follows by splitting its integral at $|y|=r/2$ and treating the region near $y=x$ with the pointwise decay of the source. The same split for the first derivative gives the flux limit.

If there is one boundary and $M=\kappa A/(4\pi)$, equality holds in the Penrose inequality. Its rigidity statement gives the spatial Schwarzschild slice. Hence $\rho=0$. The weak energy condition makes $P$ positive semidefinite, and \eqref{eq:smarr} gives $\int_XN\operatorname{tr}_hP=0$. Thus $P=0$. The lapse is then the unique harmonic function with its Dirichlet data at the boundary and infinity. It is the Schwarzschild lapse. This proves Theorem~\ref{thm:static}.

\subsection{Scalar rigidity by mass and capacity}
Bekenstein's integrated scalar-field method gives no-hair results under sign conditions that include convex-potential cases~\cite{Bek72,H96,YD}. Heusler and Sudarsky treated the nonnegative-potential case in spherical symmetry~\cite{H95,Su}. Heusler's result includes harmonic maps into Riemannian targets. Bekenstein's spherical theorem uses nonnegative energy density and allows certain noncanonical scalar Lagrangians~\cite{Bek95}.

Without a potential, the result is known without spatial symmetry. Heusler proved that a stationary sigma-model with a Riemannian target, on a strictly stationary domain of outer communications with a nonrotating horizon, is static. He also proved that the Schwarzschild exterior is then the only maximally extended, asymptotically flat solution with a regular horizon, which need not be connected~\cite{H93}. Theorem~\ref{thm:hair} adds a nonnegative potential. It applies more generally to matter with $\rho\ge0$ and $\rho+\operatorname{tr}_hP\le0$. It assumes a static slice as above, so it does not contain Heusler's staticity statement.

In static vacuum, Bunting and Masood-ul-Alam used conformal doubling and the positive mass theorem without assuming a connected horizon~\cite{BM,YD}. Here the boundary mass--capacity inequality supplies the rigidity input.

Miao~\cite[Prop.~1]{MiaoVac} used harmonic comparison and Bray's mass--capacity theorem for static vacuum data with a positive static potential and minimal boundary. We use the comparison with a superharmonic lapse and a boundary mass--capacity theorem for the matter case. Oronzio~\cite{Or} also gives mass--capacity rigidity under connected-boundary and relative homology assumptions. We need a form that allows disconnected boundary.

Let $w$ be harmonic on $X$ with $w=0$ on the boundary and $w\to1$ at infinity. Dirichlet exhaustion and the maximum principle give $w$. To control the end, apply a positive multiple of $r^{-\alpha}$, $0<\alpha<1$, as a superharmonic barrier for $1-w$ on a large exterior annulus. The decay of $h$ preserves the sign of its flat Laplacian near infinity. Choose $\alpha$ with $p+\alpha>1$. Interior estimates on rescaled annuli then give $\partial^j(1-w)=O(r^{-\alpha-j})$ for $j\le2$. In flat coordinates $\Delta_{\mathbb R^3}(1-w)=O(r^{-2-p-\alpha})$, so the same Newton potential argument gives $w=1-C/r+O(r^{-1-\epsilon})$ for small $\epsilon>0$. By Green's identity $C=(4\pi)^{-1}\int_X|\nabla w|^2\,dV_h$ is the normalized capacity.

Under the hypotheses of Theorem~\ref{thm:hair}, $\Delta_hN\le0$. The maximum principle with the same boundary values gives $N\ge w$, hence $M\le C$ by comparison of the $1/r$ coefficients. The boundary mass--capacity inequality gives $M\ge C$ with equality only for the spatial Schwarzschild exterior. This step uses Corollary~1.12 of Bi and Zhu's 2025 preprint~\cite{BZ}, based on Bray's conformal argument~\cite[Thm.~9]{B}. An orientable three-manifold is spin. The boundary need not be connected, and the decay and scalar curvature satisfy the hypotheses stated there. No smooth doubling of the spacetime is required.

Thus $M=C$ and the slice is Schwarzschild. If $N-w$ is not zero, it is positive in the interior by the strong maximum principle. Outside a large sphere it dominates a positive multiple of $1-w$, by comparison on that sphere and at infinity. This contradicts $M=C$. Therefore $N=w$ and $\rho=0$. From \eqref{eq:static} we have $\operatorname{tr}_hP=0$. The Schwarzschild lapse satisfies $\nabla_h^2N=N\operatorname{Ric}_h$, so the spatial stress vanishes too.

For a time-independent scalar field with positive definite target metric, the stress has $\rho=\tfrac12|D\varphi|^2+V$ and $\rho+\operatorname{tr}_hP=-2V$. Thus the theorem applies. From $\rho=0$ we get $D\varphi=0$ and $V=0$. This proves Theorem~\ref{thm:hair}. Heusler proposed the single-horizon argument via \eqref{eq:smarr} and the mass comparison~\cite{H95,H96}. The mass--capacity argument does not require the temperature estimate or restrict the number of boundary components. It does require time independence of the fields and makes no claim about stationary scalar configurations with time dependence.

For example, Nojiri and Odintsov construct static metrics with scalar hair in a constrained four-field model~\cite{NO}. Their field ansatz identifies one scalar with the time coordinate. It is not in the scalar class of Theorem~\ref{thm:hair}.

\subsection{Circular stationary slices}
\begin{proposition}\label{prop:circ}
Under the hypotheses of Theorem~\ref{thm:T} with the weak energy condition, suppose $\mathcal D=\mathbb R\times\mathring X$ has the circular form
\[
 g=-N^2dt^2+h_{ij}(dx^i-\omega\Phi^i dt)(dx^j-\omega\Phi^j dt).
\]
Here $K=\partial_t$, $N>0$, all data are stationary, and the axial Killing field $\Phi$ is tangent to the slices and preserves $N$ and $\omega$. The closure of the zero slice is smooth and complete with sole boundary $S$, and has the spatial falloff of the static class and $R_h=O(r^{-s})$, $s>3$. Then its ADM mass satisfies $M\ge\sqrt{A/(16\pi)}\ge\kappa A/(4\pi)$.
\end{proposition}

Yang, Li and Cai conjectured two mass inequalities under the null energy condition and proved their static spherical case~\cite[Conj.~1 and Sec.~II]{YLC}. The two estimates above give $2M\ge\sqrt{A/(4\pi)}$ and, by addition, $3M\ge\sqrt{A/(4\pi)}+\kappa A/(4\pi)$. This applies to the one-boundary static class and the circular class above with their stated hypotheses. It does not settle the conjecture under the null energy condition alone.

Khodabakhshi, L\"u and Yang~\cite{KLY} proposed a different mass--area--temperature bound and proved it in spherical symmetry under null and trace energy conditions. Lu, L\"u and Yang~\cite{LLY} relate Penrose-like bounds to specific heat under separate thermodynamic assumptions. These results do not give the stationary fixed-area temperature bound of Theorem~\ref{thm:T}.

\begin{proof}
The slice curvature has $k_{ij}=\pm(\partial_i\omega\,\Phi_j+\partial_j\omega\,\Phi_i)/(2N)$ in the interior, so $\operatorname{tr}_h k=0$. The Hamiltonian constraint gives $R_h=16\pi\rho+|k|^2\ge0$. At the bifurcation surface the boost forces both null second fundamental forms to vanish. Thus $S$ is minimal in the zero slice.

Use the area minimization argument of Section~\ref{sec:hull}. If $S$ is not outer area minimizing, an invariant union of interior minimal components exists. On this union $k(\nu,\nu)=0$, since its normal $\nu$ is orthogonal to $\Phi$. Therefore its two null expansions vanish. With $\tau=N^{-1}(K+\omega\Phi)$ the future normal, each null direction $\tau\pm\nu$ has Killing energy $N>0$. First arrivals on the end occur at finite times because the union lies in $I^-(\mathcal E)$ and the end is connected. They are bounded below on each orbit because $t$ is temporal on $\mathcal D$. Causal curves between points of $\mathcal D$ stay in $\mathcal D$, by its definition. Both normals are included, so Theorem~\ref{thm:light} would give $4\pi\le0$. This excludes the union. Apply Bray's inequality to the outer area minimizing boundary and Theorem~\ref{thm:T} to the horizon. This gives both inequalities.
\end{proof}
\section{Verification and scope}\label{sec:verification}

Lean~4 checks the scalar implication in the proof of Theorem~\ref{thm:T}. Its hypotheses are $A,\kappa>0$, $B,C\ge0$, \eqref{eq:optical-input}, and \eqref{eq:gb} with $\chi(S)=2-2g_S$ for $g_S\in\mathbb N$. It derives $\lambda_1>0$, $g_S=0$, the inequality in \eqref{eq:refinement}, and $\kappa^2 A\le\pi$. At equality it derives $B=C=0$ and $A\lambda_1=4\pi$. It does not derive the geometric hypotheses, verify the light-ray argument, prove Gauss--Bonnet, or check Schwarzschild rigidity.

\medskip
\noindent\begin{tabular}{@{}p{.43\linewidth}p{.51\linewidth}@{}}
\textbf{Step in the paper} & \textbf{Lean declaration} \\
Scalar implication stated above & \texttt{Challenge.frozen} (statement) \\
Derivation of all its conclusions & \texttt{Solution.answer} (proof) \\
Schwarzschild inputs at $r_0=1$ & \texttt{Check.schwarzschild\_inputs} (control)
\end{tabular}
\medskip

The code is public at
\begin{center}
\footnotesize\url{https://github.com/Nth-Research-Collective/research/tree/main/projects/hottest-black-hole}
\end{center}
The folder \path{paper/checks} contains the frozen statement \path{Challenge.lean}, the proof \path{Solution.lean}, and the comparison \path{Check.lean}. The file \path{STATEMENTS.md} gives the exact declaration map.

The replay uses Lean~4.32.2 and mathlib at this commit:
\begin{verbatim}
905b95818eb32af7874a58b427f50c1711a5e96c
\end{verbatim}

To run it, install Elan and use these commands from the project folder:
\begin{verbatim}
cd paper/checks
sh replay.sh
\end{verbatim}
The script compiles the frozen statement separately and then checks the solution against it. It also checks the scalar inputs at the Schwarzschild equality case with $r_0=1$.

\paragraph{Research-system disclosure.}
Beyond, the research system operated by Nth Research Collective, developed the arguments, prepared the code, and drafted this manuscript. The review record is automated and does not include human peer review.

\end{document}